\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Testing the bulk bond response on a single row in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, disorder chaos, link overlap, Gaussian noise, metastates}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{\bfseries Testing the bulk bond response on a single row\\in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480373}{https://doi.org/10.5281/zenodo.25480373}}
\begin{document}
\maketitle

\begin{abstract}
When all the Gaussian couplings of a spin glass are perturbed, how often do
the thermal means of neighboring spin products change very little?
For free or periodic cubes in dimension at least two, a polynomial lower
bound on this probability along one growing row characterizes a rate for
the mean squared change in the full cube along a sequence of noise levels. The row has a uniform random
location and its length can grow arbitrarily slowly. We take the volume
limit before sending the noise to zero. An inverse moment of any positive
order gives a second test using the full cube. The proof combines
independence of distant sampled windows in the limit with a lower-tail
estimate obtained by varying many individual couplings.
For free squares we also give a sufficient condition for vanishing mean
squared site overlap using just one square at each noise level.
This last test requires a lower probability bound which we do not
establish at low temperature.
\end{abstract}

\section{What a row of bonds can tell us}

Fix $d\ge2$ and $0<\beta<\infty$. In $\Lambda_L=\{1,\ldots,L\}^d$ with
$V=L^d$ sites, take free or periodic boundary conditions. Write $E_L$
for the nearest-neighbor edges, including the wrap edges in the periodic
case. The couplings $J_e$ are independent standard normals. The spins
$\sigma_x=\pm1$ have zero-field Gibbs weights
\[
 \exp\Big(\beta\sum_{e\in E_L} J_e X_e\Big),\qquad
 X_e=\sigma_x\sigma_y\quad(e=xy),\qquad m_e(J)=\langle X_e\rangle_J .
\]
Given an independent copy $G$ of $J$, perturb \emph{every} coupling by
\[
 J^t=e^{-t}J+\sqrt{1-e^{-2t}}\,G,\qquad t>0.
\]
The full response and its mean are
\begin{equation}\label{eq:bulk}
 Y_L(t)=\frac1{2V}\sum_{e\in E_L}(m_e(J)-m_e(J^t))^2,\qquad
 \E Y_L(t)=\frac1V\E\big[m(J)\cdot(m(J)-m(J^t))\big].
\end{equation}
The second quantity is the loss in expected link overlap per site
when the second of two independent thermal samples uses the perturbed
couplings.

Orient edges in the positive coordinate directions and write
$e_i=\{0,\mathbf e_i\}$ for the outgoing edges at the origin.
Use the discrete torus $\mathbb T_L=(\Z/L\Z)^d$ to index the sites
under either boundary convention, assigning mean zero to missing
wrap edges of a free cube. Let $A_L\subset\mathbb T_L$ be deterministic
with $|A_L|\to\infty$. Translate the whole set by one independent
uniform site $U$ and observe
\begin{equation}\label{eq:layout}
 Y_{A_L}(t)=\frac1{2|A_L|}\sum_{a\in A_L}
   \big(m_{U+a+e_1}(J)-m_{U+a+e_1}(J^t)\big)^2 .
\end{equation}
For instance, take $A_L=\{0,\mathbf e_1,\ldots,(\ell_L-1)\mathbf e_1\}$
with $1\le\ell_L\le L$ and $\ell_L\to\infty$ at any rate. In the
periodic case $U$ can be omitted by translation symmetry.

\begin{theorem}[A probability test on one row]\label{thm:row}
Let $f(t)>0$ tend to zero as $t\downarrow0$. The bulk condition
\begin{equation}\label{eq:rate}
 \liminf_{t\downarrow0}\frac{\limsup_{L\to\infty}\E Y_L(t)}{f(t)}<\infty
\end{equation}
is equivalent to the existence of $t_j\downarrow0$, constants
$A,c,P>0$ and sets as in \eqref{eq:layout}, possibly depending on $j$,
such that for every $j$,
\begin{equation}\label{eq:probability}
 \limsup_{L\to\infty}\Pr\{Y_{A_L}(t_j)\le A f(t_j)\}\ge c f(t_j)^P .
\end{equation}
In fact, if \eqref{eq:rate} holds one may prescribe the sets arbitrarily.
One may also replace $Y_{A_L}$ by $Y_L$ in \eqref{eq:probability}.
The bulk condition is the same for both boundary conventions.
\end{theorem}

At each fixed $t$ the mean of \eqref{eq:layout} equals $\E Y_L(t)/d$
by symmetry and the uniform translation. Thus Markov's inequality
immediately gives one direction. In the converse direction the event
could have probability tending to zero, and no upper bound on its
complement is assumed.

\begin{theorem}[Inverse moments in the full cube]\label{thm:inverse}
For every $p>0$, for all sufficiently large $L$ and every $t>0$,
\begin{equation}\label{eq:finiteinverse}
 \E Y_L(t)^{-p}\le C_{p,d,\beta}(1-e^{-t})^{-p}.
\end{equation}
For any one such $p$ and any $f$ as in Theorem~\ref{thm:row},
\eqref{eq:rate} is equivalent to
\begin{equation}\label{eq:invtest}
 \limsup_{t\downarrow0} f(t)^p\limsup_{L\to\infty}\E Y_L(t)^{-p}>0 .
\end{equation}
\end{theorem}

On free squares let $\sigma^1,\sigma^2$ be independent thermal
samples at the \emph{same} $J$ and put
\[
 R_L=L^{-2}\sum_{x\in\Lambda_L}\sigma_x^1\sigma_x^2,\qquad
 f_*(t)=t(\log(1/t))^3\quad(0<t<1).
\]
By \cite[Theorem~6]{pei-site-link-v2}, \eqref{eq:rate} with $f=f_*$
implies $\E\langle R_L^2\rangle_J\to0$. Hence either test above,
even if carried out on periodic squares, suffices for this conclusion
on free squares. The next theorem uses a single finite volume for
each $t_j$.

\begin{theorem}[One free square at each noise level]\label{thm:diagonal}
In dimension two with free boundary conditions, let $t_j\downarrow0$
with $t_{j+1}\le\theta t_j$ for a fixed $0<\theta<1$. Choose sides
$L_j$ satisfying
\begin{equation}\label{eq:diagsize}
 \frac{t_{j+1}\log L_j}{(\log(1/t_j))^2}\longrightarrow\infty .
\end{equation}
If for fixed $A,c,P>0$ and every sufficiently large $j$,
\begin{equation}\label{eq:diagprob}
 \Pr\{Y_{L_j}(t_j)\le A f_*(t_j)\}\ge c f_*(t_j)^P ,
\end{equation}
then $\E\langle R_L^2\rangle_J\to0$ along all free squares.
\end{theorem}

For example, $t_j=2^{-j}$ and $L_j=\lceil\exp(2^j j^3)\rceil$ meet
\eqref{eq:diagsize}. Theorem~\ref{thm:diagonal} uses the full square.
We obtain neither a finite-size error estimate for a row nor a
necessary condition for decay of the site overlap.

\subsection{The gap at zero noise}

The quantity behind the tests is the difference between two ways of
measuring the squared bond mean. On $\Z^d$ let $\rho_J$ be the spin
law conditional on the full disorder in the unique stationary joint law
of the disorder and a Gibbs sample \cite[Theorem~1]{stationary}.
Here stationary means invariant under simultaneous translations.
The Gibbs condition prescribes in each finite set the displayed weights
with the exterior spins fixed, including all edges meeting the set.
Define
\begin{align}
 b_e(J)&=\rho_J(X_e),\qquad u=\E b_{e_1}(J)^2,\qquad q_0=d u,\nonumber\\
 S_L&=V^{-1}\|m(J)\|^2,\qquad q=\lim_{L\to\infty}\E S_L,\qquad g=q-q_0,
 \label{eq:gap}\\
 D(t)&=\tfrac12\sum_{i=1}^d\E(b_{e_i}(J)-b_{e_i}(J^t))^2,\qquad
 a(t)=q_0-D(t).\nonumber
\end{align}
The infinite fields have the same independent Gaussian pairs per edge.
Uniqueness gives coordinate symmetry, so $a(t)/d=\E b_{e_i}(J)b_{e_i}(J^t)$
for each $i$. Both $g$ and $D(t)$ are measured per site.

\begin{theorem}[Response at fixed noise]\label{thm:gap}
The limit in \eqref{eq:gap} exists, is common to both boundaries and
satisfies $g\ge0$. For $t>0$,
\begin{equation}\label{eq:mean}
 \lim_{L\to\infty}\E Y_L(t)=g+D(t),\qquad D(t)>0,\qquad
 \lim_{t\downarrow0}D(t)=0 .
\end{equation}
\begin{enumerate}
\item If $g=0$, then for every fixed $t>0$,
\[
 Y_{A_L}(t)\to D(t)/d,\quad
 Y_L(t)\to D(t)
 \quad\text{in probability},\quad
 \lim_{L\to\infty}\E Y_L(t)^{-p}=D(t)^{-p}\quad(p>0).
\]
\item If $g>0$, for every $p>0$ and all $t,z>0$,
\begin{align}
 \limsup_{L\to\infty}\Pr\{Y_{A_L}(t)\le z\}
   &\le C_p z^p,\qquad
 \limsup_{L\to\infty}\Pr\{Y_L(t)\le z\}\le C_p z^p,\label{eq:tail}\\
 \sup_{t>0}\limsup_{L\to\infty}\E Y_L(t)^{-p}&<\infty .
 \label{eq:invbound}
\end{align}
The constants can depend on $d,\beta,p$ and are uniform in the choice
of sets in \eqref{eq:layout}.
\end{enumerate}
\end{theorem}

Thus unbounded volume upper limits of even one inverse moment as
$t\downarrow0$ characterize $g=0$. The order of limits in
\eqref{eq:invbound} matters since $Y_L(t)$ vanishes with $t$ at fixed
$L$. Theorem~\ref{thm:diagonal} does not assert $g=0$.

\begin{proof}[Deduction of the two ordered-limit tests]
Suppose \eqref{eq:rate} holds. Choose a sequence on which the limiting
mean is bounded by $C f(t_j)$ and apply Markov's inequality at a larger
threshold, using also the mean identity following
Theorem~\ref{thm:row}. Conversely, \eqref{eq:probability} excludes
$g>0$ by \eqref{eq:tail} with $p>P$. With $g=0$, the positive upper
probability at each $j$ implies $D(t_j)/d\le A f(t_j)$ by convergence
in probability, or $D(t_j)\le A f(t_j)$ in the full cube.
This proves Theorem~\ref{thm:row} given Theorem~\ref{thm:gap}.
For the inverse test, $g>0$ makes both \eqref{eq:rate} and
\eqref{eq:invtest} false. At $g=0$ these conditions compare
$D(t)/f(t)$ and its reciprocal to the power $p$, proving the equivalence.
\end{proof}

\subsection{Earlier results and the argument}

For free cubes the convergence defining $q$ is
\cite[Theorem~6]{recovery}. The free square formula for the mean
in \eqref{eq:mean} appears in \cite[Theorem~7]{recovery} with
observation noise $1-e^{-t}$, since two conditionally independent
Gaussian draws given that observation have correlation $e^{-t}$.
For fixed $t>0$ the full spatial average of the cross term
$m_e(J)m_e(J^t)$ concentrates by \cite[Theorem~1 and Corollary~2]{joining}
in free cubes. The estimate of \cite[Theorem~1]{annulus} also covers
shrinking positive times in a specified range. Neither cross term by
itself determines the two squared norms in the response.
For the same disorder in free boxes, Itoi and Sakamoto
\cite[Section 5.2, Eq.~(5.5)]{itoi} report bond-overlap concentration
for almost every temperature. Where applicable this would also control
a full-volume squared norm by conditioning on the disorder. We do not
use this assertion. We work at each fixed temperature and allow sparse
sets of bonds.

We first show that a single configuration from each system, viewed
in finitely many windows receding from each other, gives independent
copies of the two-system law in the limit. Section~\ref{sec:windows}
adapts the resampling argument of \cite[Lemma~3 and Theorems~4 and~5]{joining}
to a disjoint union of lattices with only simultaneous translation
invariance. This supplies a second moment argument on an arbitrarily
thin set. It also makes a uniformly selected local sample independent
in the limit of the squared norm averaged over that set.

In Section~\ref{sec:sparse} the excess of this squared norm over $u$
becomes a conditional mean squared error. If the random Gibbs state
giving the sample can be recovered from the sample and disorder, the
error is constant. In the other case, varying finitely many well
separated Gaussian couplings makes a small error unlikely to every
polynomial order. The two ingredients of this last step are separation
of states by finite changes of couplings (Appendix~\ref{sec:separation})
and a finite-dimensional estimate for binary variables
(Appendix~\ref{sec:dispersed}). Section~\ref{sec:inverse} proves
uniform integrability at fixed noise.

For the diagonal test in Section~\ref{sec:diagonal}, a small response
at one size bounds only an increment $D(t_j)-D(t_{j+1})$.
Even after summation this leaves the possible jump $g$.
We use the finite-dimensional estimate directly in the square to
exclude an atomless distribution of Gibbs states. With finitely many
states a matrix inequality converts the bound on $D$ into the
ordinary covariance bound of \cite[Theorem~6]{pei-site-link-v2}.

\section{Independence of distant sampled windows}\label{sec:windows}

Fix $t>0$. For one window on $\Z^d$ put
\[
 \nu_t(dJ,dJ',d\sigma,d\sigma')
   =\Pr_t(dJ,dJ')\,\rho_J(d\sigma)\rho_{J'}(d\sigma'),
\]
where $\Pr_t$ denotes the paired disorder law and $J'=J^t$.
In finite volume draw one spin configuration independently in each
system given the two disorders. Use periodic extension to read windows
and supply independent Gaussian pairs on the missing wrap edges of
free cubes. These auxiliary couplings have no effect on the spin law.

\begin{proposition}[Disjoint windows]\label{prop:windows}
Let $a_{1,L},\ldots,a_{k,L}\in\mathbb T_L$ be deterministic, for fixed
$k$, with all mutual torus distances tending to infinity. The two
disorders and the two sampled configurations viewed from
$U+a_{j,L}$, $1\le j\le k$, converge jointly on cylinders to
$\nu_t^{\otimes k}$. The same assertion for a single system follows
by restriction.
\end{proposition}

\subsection{Joint Gibbs states on a union of lattices}

Let $\mathcal L$ be the disjoint union of $k$ copies of $\Z^d$,
with edge set $\mathcal E$. In each system keep the probability
measure $\Gamma$ on spin configurations on $\mathcal L$ obtained
by reading \emph{one} finite configuration from all $k$ origins.
We call such a measure the parent of the sampled configuration.
Given $U$ and the fields, the two samples have the product of
the two parents as their law. Compactness of the spin space and
of its probability measures, and tightness of the disorder coordinates,
allow joint subsequential limits of the fields and parents.
Cylinder probabilities of samples pass to these limits. The limiting
field pairs are independent across all edges of $\mathcal L$,
and the law is invariant under translating all $k$ origins together.

Each limiting parent is almost surely Gibbs on the union.
Indeed, for a fixed finite test the required neighborhoods are disjoint
and avoid any free boundary except on a set of translations of probability
$o(1)$. The finite conditional identity, tested on spin cylinders, passes
to the limit since its Gibbs kernel is continuous in the local disorder.
One can also multiply by bounded continuous tests of the fields and
parents, which gives the identity for almost every parent.
Taking a countable determining class suffices.

For a finitely supported vector $s$ on edges put
\begin{equation}\label{eq:tilt}
 L_s\Gamma=\frac{\exp(\beta s\cdot X)}{\Gamma(\exp(\beta s\cdot X))}\Gamma .
\end{equation}
The conditional joint law of the parents given the disorders is
covariant under each fixed pair of shifts $(s,s')$ of finite support.
At $(J+s,J'+s')$ it is the image of the law at $(J,J')$ under
$(L_s,L_{s'})$, almost surely for each shift. To see this, write
$W=(J,J')$, $v=(s,s')$, and let $r_v$ be the density ratio of the
shifted Gaussian law to the original one. For bounded continuous
cylinder tests $F$ the identity is
\[
 \E F(W+v,L_s\Gamma,L_{s'}\Gamma')
     =\E\big[r_v(W)F(W,\Gamma,\Gamma')\big].
\]
On the finite test windows it follows by change of variables once
the perturbed edges are distinct and internal. On periodic extensions
a physical edge is tilted once, as any other image is outside the
fixed windows for large $L$. The density ratio has bounded second
moment because $e^{-t}<1$, so truncation passes the identity to the
limit, including the negligible exceptional translations.
The same argument on one system gives its marginal covariance.
For a single lattice the resulting translation- and tilt-covariant
kernel $\kappa_J$ on Gibbs states is called a metastate. Our
single-lattice parents are even, meaning invariant under global spin
flip, by the finite-volume symmetry.

For finite $B\subset\mathcal E$ use the coordinates
\begin{equation}\label{eq:pullback}
 J_B,\qquad D_B=(J_{B^c},L_{-J_B}\Gamma),
\end{equation}
extending a block by zero when used as a shift. These two variables
are independent. In fact, at fixed outside disorder the conditional
law of the transported parent at $x=J_B$ agrees with that at $x+s$
for almost every $(x,s)$ by covariance, the group property of
\eqref{eq:tilt} and Fubini. Changing variables to $(x,x+s)$ and using
positive density proves constancy almost everywhere. The same proof
for the pair gives independence of $(D_B,D'_B)$ from $(J_B,J'_B)$.

\subsection{What remains after all finite changes}

In the marginal of one system let $\mathcal D_B=\sigma(D_B)$,
using completed fields. Let $P_e$ denote conditional expectation
onto $\mathcal D_{\{e\}}$. In \eqref{eq:pullback}, for $e\in B$,
$\mathcal D_{\{e\}}$ is generated by $D_B$ and $J_{B\setminus\{e\}}$,
since the other couplings in $B$ can be removed or restored by tilt.
Thus $P_e$ integrates just one coordinate. These projections commute
and $\prod_{e\in B}P_e$ projects onto $\mathcal D_B$. In particular
\[
 \mathcal I=\bigcap_{e\in\mathcal E}\mathcal D_{\{e\}}
\]
is independent of the full disorder, since it is independent of
every finite block. Simultaneous translations preserve $\mathcal I$
as a field. Write $\rho_J^{\otimes\mathcal L}$ for the product of
the $k$ stationary conditional kernels, each evaluated on its own
copy of the disorder.

\begin{lemma}\label{lem:invariant}
For every spin cylinder $F$ on the union,
\begin{equation}\label{eq:invariant}
 \E[\Gamma(F)\mid J,\mathcal I]=\rho_J^{\otimes\mathcal L}(F).
\end{equation}
\end{lemma}

\begin{proof}
Let $f(J,\sigma)$ be a bounded local test, uniformly Lipschitz in
its disorder coordinates. In each copy take the same box of side $M$.
Write $I_M$ for the common set of translates keeping the test and its
edge endpoints strictly inside these boxes, discarding a fixed margin.
Then $|I_M|\sim M^d$. Prescribe exterior spins $\tau$ on all boundary
neighbors, with product Gibbs law $\mu_J^\tau$ inside the boxes.
For deterministic $|w_x|\le1$ set
\[
 T=\sum_{x\in I_M}w_x f_x,\qquad
 c(w)=\sum_{x\in I_M}w_x c_x,\qquad c_x=\E_J\mu_J^\tau(f_x).
\]
The $c_x$ are independent of the pins and for $\lambda\in\R$,
\begin{equation}\label{eq:pin}
 \E_J\mu_J^\tau\exp\{\lambda(T-c(w))\}
 \le \exp(C_f\lambda^2 M^d).
\end{equation}
Here $C_f$ may depend on $k$. We detail how the pinned estimate of
\cite[Section~3]{stationary} applies on this union.

In each copy, on every edge meeting the box set $K_e=J_e X_e$,
using the fixed pins on the exterior. Changing the summation spins
in the partition function by the sampled signs makes all pins plus.
The joint law of the disorder and one sample in the new variables
has independent fair interior spins, independent of the $K$'s, whose
density in that copy is proportional to
\[
 \exp\big(-\|K\|^2/2+\beta\textstyle\sum_e K_e\big)/Z^+(K).
\]
Here $Z^+$ is the partition function with all pins plus.
Internal $J$ can be reconstructed without the pins. This proves the
claim about $c_x$. Since $\log Z^+$ is convex, the product density
in all copies remains log-concave after multiplication by
$\exp(\|K\|^2/2)$. At fixed spins the Lipschitz constant of $T$ in
$K$ is at most $C_f M^{d/2}$ by Cauchy--Schwarz and bounded overlap of
the translated edge sets. Apply \cite[Lemma~3]{stationary} to center
$T$ at its conditional mean over $K$. Changing one spin changes
this mean by at most $C_f$, since only boundedly many translates
use that site or incident edges. Revealing the independent signs
successively and applying the bounded differences inequality supplies
the same exponential bound for the conditional mean. This proves
\eqref{eq:pin}.

Now take the $w_x$ to be translates of an $\mathcal I$-measurable
$w$, $|w|\le1$. The entire vector is independent of $J$. Conditional
on $J,\Gamma$, the Gibbs property bounds $\Gamma(|T-c(w)|)$ by the
maximum over pins of $\mu_J^\tau(|T-c(w)|)$. For fixed weights Jensen's
inequality, summation over the two signs of the deviation and
$\exp(O_k(M^{d-1}))$ choices of pins give
\[
 \E_J\max_\tau\mu_J^\tau(|T-c(w)|)
 \le C_k M^{d-1}/\lambda+C_f\lambda M^d
 \le C'_f M^{d-1/2}
\]
at $\lambda=M^{-1/2}$. We can average this bound over the weights
because the maximum is taken at the original disorder. No conditioning
of the Gaussian law on realized pins occurs.

For unit weights the same Gibbs comparison applies to
$\rho_J^{\otimes\mathcal L}$. Its stationarity thus gives
$|I_M|^{-1}\sum_x c_x\to\E_J\rho_J^{\otimes\mathcal L}(f)$.
With general weights, stationarity of $(J,\Gamma)$ and division by
$|I_M|$ now give
\[
 \E[w\,\Gamma(f)]=\E w\,\E_J\rho_J^{\otimes\mathcal L}(f).
\]
Take $f$ to be $F$ times a bounded Lipschitz disorder cylinder.
Independence of $J$ and $\mathcal I$ and a monotone class argument
give \eqref{eq:invariant}.
\end{proof}

\subsection{Gaussian contraction between systems}

\begin{proof}[Proof of Proposition~\ref{prop:windows}]
For bounded measurable $v$ and a spin cylinder $F$ put
\[
 h=v(J)\big(\Gamma(F)-\rho_J^{\otimes\mathcal L}(F)\big).
\]
For finite $B$ decompose $h$ by the orthogonal projections
\[
 \Pi_{B,A}=\prod_{e\in A}(1-P_e)\prod_{e\in B\setminus A}P_e,
 \qquad A\subset B .
\]
For fixed $n$, let $\Pi_{B,\le n}$ be the sum over $|A|\le n$.
We claim that $\|\Pi_{B,\le n}h\|_2\to0$ as $B\uparrow\mathcal E$.

Indeed, the masses $\|\Pi_{B,A}h\|_2^2$ are consistent under restriction
of $B$ by orthogonality. They specify a finite measure on subsets of
$\mathcal E$, giving these masses to the events of intersection $A$
with $B$. For any fixed finite $A$ the mass of all subsets contained
in $A$ is the squared norm of the projection of $h$ onto the common
fixed space of the $P_e$ outside $A$, by decreasing projections.
Every variable $h_0$ in this space is measurable in
$\mathcal I\vee\sigma(J_A)$. To see this, expand it in a bounded
orthonormal basis of the Gaussian coordinates $J_A$ over $D_A$
(for instance use a Walsh basis after mapping to uniforms).
Each coefficient has the form
\[
 \Big(\prod_{e\in A}P_e\Big)\big(h_0\,p(J_A)\big).
\]
It is fixed inside $A$ by construction and outside by commutation
and measurability of $p(J_A)$ there. This proves the measurability
claim. By Lemma~\ref{lem:invariant} the indicated mass vanishes.
There are countably many finite sets, so the mass of intersections
of size at most $n$ decreases to zero in an exhaustion.

Take any square-integrable $h'$ of the other system's disorder and
parent. Conditional on $D_B,D'_B$, each function depends only on
its own fresh Gaussian block. The part $(1-\Pi_{B,\le n})h$ uses
more than $n$ distinct coordinates in each product Hermite term,
hence has degree at least $n+1$. For a pair of standard normals
of correlation $e^{-t}$ the conditional expectation of the normalized
Hermite polynomial of order $j$ in one is $e^{-tj}$ times the same
polynomial in the other. This follows by conditioning
$\exp(vx-v^2/2)$ and comparing coefficients. Multiplying over
coordinates, then applying Cauchy--Schwarz over the transported data,
gives
\[
 |\E[hh']|
 \le\big(\|\Pi_{B,\le n}h\|_2+e^{-t(n+1)}\|h\|_2\big)\|h'\|_2 .
\]
The block projections agree with the marginal ones because the
fresh block is independent of both transported data. Exhaust
$\mathcal E$ and then let $n$ grow. This proves orthogonality.
In products of one parent test per system with arbitrary product
disorder multipliers, replace each parent test in turn by its
product-kernel value. The paired disorder is independent across
copies. Thus the sampled law is $\nu_t^{\otimes k}$ in every
subsequential limit.
\end{proof}

\section{The response on a growing set}\label{sec:sparse}

\subsection{Averaging and choosing a root}

The average of any bounded continuous local test of the two disorders
and samples over $U+A_L$ converges in mean square to its $\nu_t$
mean. Indeed, take two independent uniform indices in $A_L$.
Their probability of torus distance at most $R$ is bounded by
$C_d(R+1)^d/|A_L|$. For pairs with diverging distance the corresponding
second moment tends to the product of the means by
Proposition~\ref{prop:windows}. To make this uniform, take any
$r_L\to\infty$ with $(r_L+1)^d=o(|A_L|)$.
Failure of uniform convergence beyond $r_L$ would select a
contradictory deterministic sequence of pairs. The first moment
follows from the one-window case. Boundary exceptions at a fixed
test radius have expectation $o(1)$ as a fraction of the set
because the translate is uniform. Conditional expectation given
the disorders and $U$ preserves the convergence. In particular,
writing $e(a)=U+a+e_1$, we have
\begin{equation}\label{eq:cross}
 \frac1{|A_L|}\sum_{a\in A_L}m_{e(a)}(J)m_{e(a)}(J^t)
 \ \longrightarrow\ a(t)/d\quad\text{in }L^2 .
\end{equation}
Using every site in each direction gives the full cross term
$V^{-1}m(J)\cdot m(J^t)\to a(t)$.

For the squared norm, Gaussian integration by parts and
$\partial_e m_e=\beta(1-m_e^2)$ give
\[
 \E S_L=\frac{|E_L|}{V}-\frac1{\beta V}\sum_{e\in E_L}\E[J_e m_e(J)]
 \ \longrightarrow\ d-\beta^{-1}\sum_{i=1}^d\E[J_{e_i} b_{e_i}(J)] .
\]
Here we used the one-window limit and truncated the Gaussian factors
by uniform integrability. This proves existence and boundary
independence of $q$ and the formula for the mean in \eqref{eq:mean}.
The semigroup $P_s h(J)=\E[h(J^s)\mid J]$ is strongly continuous on
$L^2$ by approximation by bounded continuous cylinders. Thus
$D(s)\to0$ as $s\downarrow0$. By \cite[Corollary~2]{joining},
the series for $a(s)=\sum_i\E[b_{e_i}P_s b_{e_i}]$ in $e^{-s}$
has nonnegative coefficients of sum $q_0$ and a positive linear
coefficient. Hence $a(s)$ is decreasing and $D(s)>0$ for $s>0$.

Put
\[
 S_{A_L}=\frac1{|A_L|}\sum_{a\in A_L}m_{e(a)}(J)^2.
\]
In a subsequential limit retain its limit $S$, and root the disorder,
parent and sample at $U+a$ for a further independent uniform $a\in A_L$.
The marginal root is uniform on the entire torus. Thus the marginal
law of $(J,\Gamma)$ has an even metastate $\kappa_J$ by
Section~\ref{sec:windows}. The sample conditional on $S,J,\Gamma$
still has law $\Gamma$, by testing the finite identity on continuous
cylinders. The pair $(J,\sigma)$ is independent of $S$. Indeed,
conditional on the disorder and $U$, averaging a sample test over
the random index yields the conditional spatial average just proved
to converge to a constant. Multiply by any bounded continuous
function of $S_{A_L}$ before passing to the limit. Cylinder tests
determine independence of the full fields.

Write $e=e_1$ and $M=\Gamma(X_e)$. Uniform choice of the index
gives $\E[M^2\mid S]=S$ by testing against functions of $S$,
with vanishing boundary error. Independence of the single sample
and its disorder from $S$ gives
$\E[M b_e(J)\mid S]=\E[X_e b_e(J)\mid S]=u$ and
$\E[b_e(J)^2\mid S]=u$. Consequently
\begin{equation}\label{eq:discrepancy}
 H:=S-u=\E[(M-b_e(J))^2\mid S]\ge0,\qquad
 \E H=q/d-u=g/d .
\end{equation}
This proves $g\ge0$. We have used covariance of the marginal
metastate only. No such property given $S$ is required.

\subsection{The lower tail of the excess}

\begin{lemma}\label{lem:small}
If $g>0$, every limit in \eqref{eq:discrepancy} satisfies
$\Pr\{H\le z\}\le C_p z^p$ for every $p,z>0$, uniformly over the
sets, subsequences and boundaries.
\end{lemma}

\begin{proof}
Theorem~2 of \cite{recovery} gives two alternatives for the posterior
distribution of the even parent $\Gamma$ given $(J,\sigma)$.
If it is almost surely a point mass, the parent is a function of
$(J,\sigma)$. The independence just proved gives $H=g/d$
almost surely, which suffices.

Otherwise the posterior is atomless almost surely. Integrating it
over the sample gives an atomless $\kappa_J$ almost surely.
By Lemma~\ref{lem:separation} the law $K_e(J)$ of $M$ given $J$
is then atomless, and the conditional law $K_e(J)$ is common to
the possible metastates. With
\begin{equation}\label{eq:single}
 F_x(a)=\frac{a+\tanh(\beta x)}{1+a\tanh(\beta x)},\qquad
 K_e^0=(F_{-J_e})_\#K_e(J),
\end{equation}
$K_e^0$ is a function of $J_{\ne e}$ alone, and
$b_e(J)=\int F_{J_e}(a)\,dK_e^0(a)$.
Here $\#$ denotes image measure. The formula for $F_x$ follows by
tilting a binary sign of mean $a$ by $\exp(\beta x X)$.
The common law assertion is important for the uniformity in the lemma.

We apply Proposition~\ref{prop:dispersed} of
Appendix~\ref{sec:dispersed}. Its experiment requires for each
finite $n$ a probability $\nu^0$ on $n$ signs and measures
$K_i^0$ on $[-1,1]$, jointly independent of a vector $x$ of
independent standard normals. The $K_i^0$ are independent copies
of a random measure with almost surely infinite support and the tuple
$((K_i^0)_i,x)$ must be independent of $H$. On tilting $\nu^0$ to
$\nu_x\propto\exp(\beta x\cdot X)\nu^0$ the discrepancies must satisfy
\begin{equation}\label{eq:experiment}
 \E\left[\left(\nu_x(X_i)-\int F_{x_i}(a)\,dK_i^0(a)\right)^2
                    \,\middle|\,H\right]\le H,\qquad 1\le i\le n.
\end{equation}
The proposition gives the asserted bounds for every power. Its
proof uses a finite test on randomly selected coordinates.
If all discrepancies are small, the derivative matrix can have
only a bounded number of large singular values outside a set of small
Gaussian probability. On the resulting low-dimensional space,
interpolating the functions $F_x$ limits the Gaussian measure of the
possible coordinates when the target measures have sufficiently
many support points.

To construct the experiment, choose $n$ independent uniform indices
in $A_L$ and take a further joint limit along the given subsequence.
Keep $S$, the rooted disorders and parents, and the joint law
$\nu$ of the $n$ tested signs from one configuration. Its means
are the corresponding rooted parent means. Each marginal still
satisfies \eqref{eq:discrepancy}. The $n$ rooted disorders are
mutually independent and jointly independent of $S$. For products
of disorder cylinder tests, conditioning on $J,U$ and averaging over
the indices gives the product of their empirical averages. Each
average converges in $L^2$ to a constant, so the identity persists
when multiplied by any bounded continuous function of $S_{A_L}$.
This proves the asserted independence in the limit.

Let $x_i$ be the tested coupling of root $i$ and take $K_i^0$ from
\eqref{eq:single} on that root's disorder. Remove the $n$ tested
couplings from $\nu$ by inverse tilt, obtaining $\nu^0$.
To check joint independence of $(\nu^0,(K_i^0)_i)$ from $x$, first
replace each target by a continuous function of a fixed finite
window excluding its own coordinate. Such approximations converge
in probability in the weak topology, by cylinder approximation
on a countable determining family of tests on $[-1,1]$ and
approximation of random measures by finite mixtures.
For fixed windows, except on events of probability $o(1)$ depending
only on positions, the windows are disjoint and internal, and the
tested bonds are distinct. In the finite system, conditional on
these positions, the deleted probability and the approximants
use only the remaining couplings. The tested coordinates have the
same independent Gaussian law at all such positions. Continuity
of finite tilts passes this independence to the limit. Then let
the approximation error tend to zero. Separately, all the targets
and $x$ together are independent of $H$ since they are functions
of the rooted disorders. Restoring the tilt gives $\nu=\nu_x$ and
\eqref{eq:discrepancy} yields \eqref{eq:experiment} with equality.
This construction uses no independence of $\nu^0$ from $H$.

The number of indices was fixed before taking each volume limit.
Thus the experiment is available for every finite $n$ with the
same law of $H$ and the same target distribution. The constants
from Proposition~\ref{prop:dispersed} are therefore uniform.
\end{proof}

\begin{proof}[Proof of the probability assertions of Theorem~\ref{thm:gap}]
Take a joint subsequential limit of the two squared norms on the
set, writing $H,H'$ for their excesses over $u$. By
\eqref{eq:cross} the limiting response is
\[
 \tfrac12(H+H')+D(t)/d .
\]
Both excesses are nonnegative. If $g=0$ both vanish by
\eqref{eq:discrepancy}. If $g>0$, the closed-set upper bound and
Lemma~\ref{lem:small} give \eqref{eq:tail} for the set since the
limit dominates $H/2$. This works along a subsequence realizing
the upper limit of the probability, with constants independent
of $t$. For the full response take all sites in each of the $d$
directions. At zero gap sum the convergences, and at positive gap
bound the response below by any one of the nonnegative directional
terms.
\end{proof}

\section{Inverse moments of the full response}\label{sec:inverse}

\begin{proof}[Proof of \eqref{eq:finiteinverse}]
Set $\Delta=J^t-J$ and
$K_x=\sum_{e\ni x}(|J_e|+|J^t_e|)$. Work at any point of the
segment from $J$ to $J^t$. Color the graph properly with at most
$2d+1$ colors. Conditional on the spins outside one color the
remaining spins are independent. Each has variance at least
$e^{-2\beta K_x}$ by the binary conditional law.
For a color class $I$, conditional variance therefore gives
\[
 \operatorname{Var}(\Delta\cdot X)\ge
 \sum_{x\in I}e^{-2\beta K_x}
 \left\langle\left(\sum_{y\sim x}\Delta_{xy}\sigma_y\right)^2\right\rangle .
\]
For each neighbor $y$, now condition on all sites except $y$
inside the expectation. Its conditional variance gives the lower
bound $\Delta_{xy}^2 e^{-2\beta K_y}$. Averaging these bounds over
the neighbors, then over colors, yields
\[
 \operatorname{Var}(\Delta\cdot X)\ge
 c_d\sum_{e=xy}w_e\Delta_e^2,\qquad
 w_e=e^{-2\beta(K_x+K_y)}.
\]
Along the segment parameterized by $J+s\Delta$, the derivative of
$\Delta\cdot m$ is $\beta\operatorname{Var}(\Delta\cdot X)$.
Integration and Cauchy--Schwarz give
\begin{equation}\label{eq:weighted}
 Y_L(t)\ge c_{d,\beta}(1-e^{-t})
 \frac{(\sum_e w_e Z_e^2)^2}{V\sum_e Z_e^2},
 \qquad Z_e=\frac{\Delta_e}{\sqrt{2(1-e^{-t})}} .
\end{equation}
The $Z_e$ are independent standard normals. They may depend on
the weights.

Let $N=|E_L|$ and use a bar for averages over the $N$ edges.
By the arithmetic-geometric mean inequality, the negative $p$th
power of the fraction in \eqref{eq:weighted} is at most
\[
 (V/N)^p\,(\overline{Z^2})^p\,
 \exp\{4p\beta\,\overline{K_x+K_y}\}\prod_e |Z_e|^{-4p/N}.
\]
Apply H\"older's inequality with exponents $3,3,3$. The first
two random factors have bounded third moments by Gaussian moments,
Jensen's inequality and bounded degree, uniformly in $t$.
For the exponential factor each edge involves only a bounded
number of absolute Gaussian variables, so H\"older's inequality
also handles their dependence. The last factor has third moment
$(\E|Z|^{-12p/N})^N$ for a standard normal $Z$. This is bounded
for $N>24p$ since $\log\E|Z|^v$ has bounded derivative on
$[-1/2,0]$ and vanishes at zero. This proves \eqref{eq:finiteinverse}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:gap}]
Increasing $p$ in \eqref{eq:finiteinverse} gives uniform integrability
of $Y_L(t)^{-p}$ for each fixed $t>0$. At $g=0$, convergence in
probability to $D(t)>0$ now gives convergence of the inverse moments.

At $g>0$ every subsequential weak limit $Y$ at fixed $t$ satisfies
$\Pr\{Y\le z\}\le C_P z^P$ for every $P>0$ by the same domination
by $H/2$ used in the probability proof. Taking $P>p$ and integrating
the lower tail gives
\[
 \E Y^{-p}\le 1+p\int_0^1 C_P z^{P-p-1}\,dz .
\]
This bound is independent of $t$. At each fixed $t$ uniform
integrability passes the bound to the volume upper limit, giving
\eqref{eq:invbound}.
\end{proof}

\section{One square at each noise level}\label{sec:diagonal}

We now prove Theorem~\ref{thm:diagonal}. Throughout this section
$d=2$ and the boundary is free. Use
$[v,w]=L^{-2}v\cdot w$ on bond vectors, and write
$\delta(s,L)=\exp(-c_0\sqrt{s\log L})$ for $0<s\le2$.
The positive constant $c_0$ can be decreased in consecutive bounds.
All constants are independent of $j$.

\subsection{An increment of the stationary response}

Let $T_s=[m(J),m(J^s)]$. The conditional-mean estimate of
\cite[Theorem~1]{annulus} with correlation $e^{-s}$ gives
\begin{equation}\label{eq:concentration}
 \E|T_s-a(s)|^2\le C\delta(s,L)
\end{equation}
since $1-e^{-s}\ge c s$ on this interval. Conditioning on $J$ gives
the same bound for $[m,P_s m]$. For $[P_s m,P_s m]$, take two
conditionally independent perturbations of $J$ at time $s$.
Their correlation is $e^{-2s}$, so \eqref{eq:concentration} at
$2s$ and conditioning give the bound with center $a(2s)$ for
$0<s\le1$.

Fix $0<s\le t\le1$ and $h>0$. Discard an event of probability at
most $C\delta(s,L)/h^2$ so that $|T_t-a(t)|\le h$, and the two
smoothed inner products at $s$ are within $h$ of their centers at
both $J$ and $J^t$. At either field we have
\begin{equation}\label{eq:normlower}
 [m,m]\ge2[m,P_s m]-[P_s m,P_s m]
 \ge 2a(s)-a(2s)-3h\ge a(s)-3h .
\end{equation}
If $\Pr\{Y_L(t)\le h\}>C\delta(s,L)/h^2$, some realization obeys
all these bounds and $Y_L(t)\le h$. Expressing $Y_L$ as the average
of the two squared norms minus $T_t$ gives
\begin{equation}\label{eq:increment}
 D(t)-D(s)=a(s)-a(t)\le5h .
\end{equation}

Set $s=t_{j+1}$, $t=t_j$, $L=L_j$ and $h=A f_*(t_j)$.
By \eqref{eq:diagsize}, the discarded probability is
$o(f_*(t_j)^M)$ for every fixed $M>0$. Hence
\eqref{eq:diagprob} supplies \eqref{eq:increment} for all
sufficiently large $j$. As $D(t)\to0$ at zero,
\begin{equation}\label{eq:telescoped}
 D(t_j)\le5A\sum_{i\ge j} f_*(t_i)\le C_{\theta,A} f_*(t_j).
\end{equation}
Indeed $f_*(t)/\sqrt t$ is increasing near zero, so successive
terms decrease by at least the geometric factor $\sqrt\theta$.

\subsection{Ruling out an atomless law of parents}

Fix an even metastate $\kappa_J$, for instance a subsequential
limit at a uniform root. Suppose it is atomless almost surely.
Lemma~\ref{lem:separation} gives the atomless measures $K_e^0$
and the representation of $b_e$ in \eqref{eq:single}.
We will use the finite estimate of Lemma~\ref{lem:fibre} since
the target measures we construct here vary with the square.

Abbreviate $t=t_j$, $L=L_j$, $h=A f_*(t)$ and
$E=\{Y_L(t)\le h\}$. With $s=t$ in \eqref{eq:normlower}, the
exceptional probability is again smaller than every fixed power
of $f_*(t)$. Outside this exception, on $E$,
\[
 [m(J),m(J)]+[m(J^t),m(J^t)]\le 2a(t)+4h .
\]
The second norm is at least $a(t)-3h$, so the first is at most
$a(t)+7h$. The concentration bounds for the two smoothed inner
products and $a(2t)\le a(t)$ give
\begin{equation}\label{eq:smoothing}
 [m-P_t m,m-P_t m]\le10h\quad\text{at }J.
\end{equation}

Extend the disorder independently to the whole lattice.
For an edge $e$ let $A_e(R)$ consist of all positively oriented
edges whose initial vertices are at sup distance at most $R$
from the initial vertex of $e$. Take $R=\lfloor L^{1/4}\rfloor$.
We use the following two estimates of \cite[Theorem~4]{annulus},
at observation noise $1-e^{-2t}$ and hence correlation $e^{-t}$,
\begin{align*}
 L^{-2}\sum_{e\in E_L}\E|P_t m_e-P_t b_e|^2&\le C\delta(t,L),\\
 L^{-2}\sum_{e\in E_L}
 \E|P_t m_e-\E[P_t m_e\mid J_{A_e(R)}]|^2&\le C\delta(t,R).
\end{align*}
The semigroup is evaluated at $J$, which has the law of the
observed standard Gaussian field. Extra coordinates outside the
square are independent of the finite function. By contraction of
conditional expectation,
\begin{equation}\label{eq:localapprox}
 L^{-2}\sum_{e\in E_L}
 \E|P_t m_e-\E[P_t b_e\mid J_{A_e(R)}]|^2\le C\delta(t,R).
\end{equation}

Let $\mathcal H_L$ consist of horizontal edges with $A_e(R)$
internal to the square, so $|\mathcal H_L|\sim L^2$.
For $e\in\mathcal H_L$ form the random probability measure and
its response
\[
 \widehat K_e=\E[K_e^0((J^t)_{\ne e})\mid J_{A_e(R)\setminus\{e\}}],
 \qquad B_e(x)=\int F_x(a)\,d\widehat K_e(a).
\]
The conditional expectation of a measure is taken against
continuous tests. It integrates both the omitted disorder and the
noise. Since the off-edge field is independent of the pair
$(J_e,J_e^t)$ and $|\partial_x F_x(a)|\le\beta$,
\begin{equation}\label{eq:localtilt}
 |\E[P_t b_e\mid J_{A_e(R)}]-B_e(J_e)|
 \le C_\beta(\sqrt t+t|J_e|).
\end{equation}
Indeed the difference uses $F_{J_e^t}$ in place of $F_{J_e}$,
and the right hand side bounds $\beta\E[|J_e^t-J_e|\mid J_e]$.
This conditional estimate lets us handle an error of order $t$
in mean square even on the rare event $E$.

Except on probability $O(L^{-2})$, the average of $J_e^2$ over
$\mathcal H_L$ is bounded by two. By \eqref{eq:diagsize} both
$L^{-2}$ and $\delta(t,R)$ decay faster than every fixed power of
$f_*(t)$. Apply Markov's inequality in \eqref{eq:localapprox} at
threshold $h$ for the squared error. Combining
\eqref{eq:smoothing}--\eqref{eq:localtilt}, and using $t=O(h)$,
gives, with conditional probability $1-o(1)$ given $E$,
\begin{equation}\label{eq:averagederror}
 L^{-2}\sum_{e\in\mathcal H_L}|m_e(J)-B_e(J_e)|^2\le C h .
\end{equation}

For a fixed nonnegative integer $\ell$, the $\ell$th moment of
$\widehat K_e$ converges in $L^2$ to that of $K_e^0(J_{\ne e})$,
uniformly in these translated edges. In fact it is the conditional
expectation of $P_t$ applied to that moment, given the local
off-edge field. Strong continuity of $P_t$ controls the first
error, and approximation by finite cylinders controls the second
as $R\to\infty$. For every fixed $r$ the matrix of moments of
$K_e^0$ through polynomial degree $r+1$ is almost surely positive
definite, because a nonzero polynomial has only finitely many
zeros. Hence for any $\eta_0>0$ there are $K<\infty$ and $\eta>0$
such that each edge fails the joint test
\begin{equation}\label{eq:momenttest}
 |J_e|\le K,\qquad
 \left(\int a^{l+m}\,d\widehat K_e(a)\right)_{0\le l,m\le r+1}
       \ge\eta\,\mathrm{Id}
\end{equation}
with probability at most $\eta_0$ for all sufficiently large $j$.
This step requires no rate of convergence of the moments.
Indicators for disjoint neighborhoods are independent. The variance
of the empirical fraction of failures is therefore $O(R^2/L^2)$,
so by \eqref{eq:diagsize} and \eqref{eq:diagprob} that fraction
is at most $2\eta_0$ with conditional probability $1-o(1)$ given $E$.

Take $\varepsilon=h^{1/4}$, $n=\lceil\varepsilon^{-1/16}\rceil$
and fix $p>4P$. Choose $r,k$ and the exponents of
Lemma~\ref{lem:fibre} for this $p$, then $\eta_0<1/(100k)$ and
$K,\eta$ as above. Independently of the fields choose $n$ uniform
edges $e(1),\ldots,e(n)$ from $\mathcal H_L$, conditioning the
independent draws on pairwise disjoint neighborhoods $A_{e(i)}(R)$.
The probability of the conditioning event is
$1-O(n^2R^2/L^2)=1-o(1)$. Set $x_i=J_{e(i)}$ and delete these
couplings from the Gibbs measure. The joint law $\nu^0$ of the $n$
bond signs after deletion and the measures $K_i^0=\widehat K_{e(i)}$
are jointly independent of $x$, conditional on the positions.
The law of $x$ is the same product Gaussian for every admissible
choice. Restoring the couplings gives precisely $\nu_x$ of
Appendix~\ref{sec:dispersed}.

For clarity, use the four events of Lemma~\ref{lem:fibre}.
The event $\mathcal A$ requires all $n$ discrepancies to be at
most $\varepsilon$ in absolute value. The event $\mathcal R$
bounds the $r$th singular value of their normalized derivative
matrix. On $\mathcal R$ the event $\mathcal T$ tests the clipped
projections and products of the signs for an independent uniform
ordered tuple $I$ of $k$ distinct indices. The event $\mathcal B$
requires \eqref{eq:momenttest} on that tuple.
By \eqref{eq:averagederror} and the bound on the fraction of failures,
\[
 \Pr(\mathcal A^c\mid E)\le o(1)+O(nh/\varepsilon^2)=o(1),\qquad
 \Pr(\mathcal B^c\mid E)\le 2k\eta_0+o(1).
\]
Both bounds follow by a union bound under independent draws
and division by the probability of disjointness.

Now $\Pr(E)\ge\varepsilon^p$ eventually by \eqref{eq:diagprob}.
Lemma~\ref{lem:fibre} gives
$\Pr(\mathcal A\setminus\mathcal R)=o(\varepsilon^p)$
unconditionally and a uniform $o(1)$ probability over $I$ of
failure of $\mathcal T$ on $\mathcal R$. Since $I$ is independent
also of $E$, it follows that
\[
 \Pr(\mathcal A\cap\mathcal R\cap\mathcal T\cap\mathcal B)
 \ge \varepsilon^p/2
\]
eventually. The intersection is exactly the event $G$ of the lemma,
which has unconditional probability $o(\varepsilon^p)$. The lemma
applies uniformly in the joint law of the deleted probability and
targets. In particular we never apply a Gaussian estimate after
conditioning on $E$. The contradiction rules out an almost surely
atomless even metastate.

\subsection{From finitely many parents to ordinary bond covariances}

By \cite[Theorem~1]{recovery}, the remaining alternative is a unique
even metastate $\kappa_J$, uniform almost surely on $K<\infty$
parents for a deterministic $K$. We allow $K>1$.
Write
\[
 C^\Gamma_{ef}=\Gamma(X_e X_f)-\Gamma(X_e)\Gamma(X_f),\qquad
 \bar C_{ef}=\E_{\kappa_J} C^\Gamma_{ef}.
\]
For a finite edge set $B$, use a subscript $B$ for restriction
of both indices to $B$, and $\|\cdot\|_F$ for the Frobenius norm.
Pointwise in the disorder,
\begin{equation}\label{eq:matrix}
 \E_{\kappa_J}\|C^\Gamma_B\|_F^2\le K\|\bar C_B\|_F^2 .
\end{equation}
Indeed two positive semidefinite matrices $U,W$ have
$\operatorname{tr}(UW)\ge0$. The squared norm of the sum of
the $K$ covariance matrices therefore dominates the sum of their
squared norms.

On a finite block the pullback \eqref{eq:pullback} represents
$b_e$ by averaging the tilted means over a fixed law of transported
parents. Their mixing weights stay fixed as the couplings vary.
Differentiating the binary tilt gives
\[
 \partial_f b_e=\beta\bar C_{ef},\qquad
 \partial_f^2 b_e=-2\beta^2\E_{\kappa_J}
                      [\Gamma(X_f)C^\Gamma_{ef}] .
\]
Both derivatives are bounded. We adapt the degree estimate in the
proof of \cite[Theorem~6]{pei-site-link-v2} to these averaged
derivatives. In the orthonormal product Hermite expansion of $b_e$
on the full disorder let $\widehat b_e(\alpha)$ be the coefficient
of the finite multi-index $\alpha$. Set
\[
 n_B(\alpha)=\sum_{f\in B}\alpha_f,\qquad
 M_i=\sum_{e\in B}\sum_\alpha n_B(\alpha)^i\widehat b_e(\alpha)^2
 \quad(i=1,2).
\]
Integration by parts and Parseval give the squared derivative
norms with multipliers $\alpha_f$ and $\alpha_f(\alpha_f-1)$
for first and second derivatives. Consequently
\begin{align*}
 M_1&=\beta^2\E\|\bar C_B\|_F^2,\\
 M_2&\le |B|\left(M_1+\sum_{e,f\in B}\E|\partial_f^2 b_e|^2\right)
      \le |B|(1+4\beta^2 K)M_1 .
\end{align*}
The first inequality uses $n_B^2\le|B|\sum_{f\in B}\alpha_f^2$.
The second follows by Jensen's inequality and \eqref{eq:matrix}.

For $t|B|\le1$, the total Hermite degree dominates $n_B$, so
$1-e^{-v}\ge v/(1+v)$ for $v\ge0$ and Cauchy--Schwarz yield
\[
 |B|D(t)\ \ge\ \sum_{e\in B}\E[b_e(b_e-P_t b_e)]
 \ \ge\ \frac{tM_1^2}{M_1+tM_2}\ \ge\ c_{\beta,K}t M_1 ,
\]
with the fraction taken as zero for $M_1=0$.
Indeed the first sum equals $|B|D(t)/2$ by coordinate symmetry,
and the lower estimate applies Cauchy--Schwarz to the two factors
$\sqrt{n_B/(1+tn_B)}$ and $\sqrt{n_B(1+tn_B)}$ with the squared
coefficients as weights. By \eqref{eq:matrix},
\begin{equation}\label{eq:covblock}
 \sum_{e,f\in B}\E\E_{\kappa_J}(C^\Gamma_{ef})^2
       \le C_{\beta,K}|B|\,D(t)/t .
\end{equation}

Let $\operatorname{dist}_*(e,f)$ be the minimum sup distance
between endpoints, as in \cite{pei-site-link-v2}. Choose $B$
to contain both outgoing directions at every site of a square of
side $4(s+2)$ for an integer $s\ge1$. From every site at distance
at least $s+2$ from its boundary, all pairs starting with an
outgoing edge there and having $\operatorname{dist}_*(e,f)\le s$
are included. There are at least $c|B|$ such sites. Stationarity
and \eqref{eq:covblock} thus give
\[
 \sum_{i=1}^2\sum_{\operatorname{dist}_*(e_i,f)\le s}
     \E\E_{\kappa_J}(C^\Gamma_{e_i f})^2\le C_{\beta,K}D(t)/t
 \qquad(t|B|\le1).
\]
Take $s_j=\lfloor t_j^{-1/2}/16\rfloor$, so $t_j|B|\le1$
eventually. By \eqref{eq:telescoped} the bound is $C(\log s_j)^3$.

Finally define the ordinary finite-square sum over ordered pairs by
\[
 H_L([0,s])=L^{-2}
 \sum_{\substack{e,f\in E_L\\\operatorname{dist}_*(e,f)\le s}}
 \big(\langle X_eX_f\rangle_J-m_e(J)m_f(J)\big)^2 .
\]
For each fixed $s=s_j$, its expectation tends as $L\to\infty$ to
the preceding infinite-volume sum. Indeed, in any subsequence take a
further limit retaining the full parent at a uniform root. The
rooted sum is a bounded continuous local function of this parent
at fixed $s$, up to a vanishing fraction of boundary roots.
Every such limit has the same even metastate. Jensen's inequality
therefore gives
\[
 \limsup_{L\to\infty}\E\sqrt{H_L([0,s_j])}\le C(\log s_j)^{3/2}.
\]
The distance criterion of \cite[Theorem~6]{pei-site-link-v2}
requires this bound along some unbounded sequence of fixed cutoffs.
It implies $\E\langle R_L^2\rangle_J\to0$ over all free squares,
completing the proof of Theorem~\ref{thm:diagonal}.

\appendix
\section{Separation by a single bond mean}\label{sec:separation}

Consider the zero-field model on $\Z^d$, $d\ge2$, with independent standard
Gaussian couplings and $0<\beta<\infty$. A parent $\Gamma$ is a Gibbs measure,
and $X_e=\sigma_u\sigma_v$ for $e=uv$. Write
\[
 L_s\Gamma=\frac{\exp(\beta s\cdot X)}{\Gamma(\exp(\beta s\cdot X))}\,\Gamma,
 \qquad F_x(a)=\frac{a+\tanh(\beta x)}{1+a\tanh(\beta x)}
 \quad(-1\le a\le1)
\]
for a finitely supported shift $s$ and a scalar $x$, respectively.
A shift $x$ on $e$ alone changes $\Gamma X_e$ to $F_x(\Gamma X_e)$,
by expanding $\exp(\beta xX_e)$ using $X_e^2=1$.
In particular $F_x\circ F_y=F_{x+y}$.

\begin{lemma}\label{lem:separation}
Let $\kappa_J$ be a translation-covariant probability kernel on even parents
such that $\kappa_{J+s}=(L_s)_\#\kappa_J$ almost surely for each fixed
finite shift $s$. Evenness means invariance under simultaneous reversal
of all spins. For a fixed edge $e$ let
\[
 K_e(J)=\operatorname{Law}_{\kappa_J}(\Gamma X_e),\qquad
 K_e^0=(F_{-J_e})_\# K_e(J).
\]
The measure $K_e^0$ is a function of the couplings off $e$ up to a null set.
Both random measures are the same almost surely for any two such kernels.
In terms of the conditional bond mean $b_e(J)$ in the stationary law of
one Gibbs sample,
\[
 b_e(J)=\int F_{J_e}(a)\,K_e^0(da).
\]
If $\kappa_J$ is atomless almost surely, then $K_e(J)$ and $K_e^0$
are atomless almost surely.
\end{lemma}

\begin{proof}
We first describe how to vary a finite set of couplings. Take either one
parent or two conditionally independent parents given $J$. For a finite
edge set $B$ write $x=J_B$, extending by zero when forming a shift, and
replace each parent by $\Lambda=L_{-x}\Gamma$. Given $J_{B^c}$, the
resulting parent or pair is independent of $x$. In fact, for every fixed
$u\in\R^B$ the conditional laws of the transformed parents at $x$ and
$x+u$ agree almost everywhere by covariance and $L_{-(x+u)}L_u=L_{-x}$.
The Gaussian density is strictly positive. Integrating in $u$ and changing
variables to $(x,x+u)$ gives equality for almost every pair of arguments
for almost every $J_{B^c}$. Here we can test the laws on a countable
determining family. Thus the conditional law is constant almost everywhere
in $x$. This also proves the measurability assertion for $K_e^0$ by taking
$B=\{e\}$.

By the stationary one-sample theorem \cite[Theorem~1]{stationary},
the barycenter of $\kappa_J$ has bond mean $b_e(J)$. This gives the
displayed identity and, by covariance, for all rational $s$ simultaneously,
\[
 b_e(J+s\mathbf 1_e)=\int F_s(a)\,K_e(J)(da)
 \quad\text{almost surely},
\]
where $\mathbf 1_e$ denotes the unit vector on $e$. Gaussian equivalence
under each shift allows the same version of $b_e$ for both kernels.
For $t=\tanh(\beta s)$ one has
\[
 1-tF_s(a)=\frac{1-t^2}{1+ta}.
\]
The rational shifts therefore determine $\int (1+ta)^{-1}K_e(J)(da)$
on a dense subset of $(-1,1)$. Its power series about zero gives all
moments, which determine a measure on $[-1,1]$ by polynomial approximation.
This proves both assertions of equality.

\smallskip
\noindent\emph{Separation on a cube.}
Consider two distinct even spin laws giving positive mass to every finite
spin pattern. Gibbs parents have this positivity by the finite-temperature
specification, and any finite tilt preserves it. Choose a finite cube of side
at least three containing $e$ and a cylinder on which the laws differ.
The two distributions of the internal edge products differ as well.
Indeed these products determine the spins on the connected cube up to a
common flip, and evenness gives the two assignments equal mass.

Write $B$ for the internal edges. For either law $\lambda$ form the polynomial
\[
 P_\lambda(u)=\lambda\left(\prod_{f\in B:\ X_f=1} u_f\right).
\]
It has degree one in each variable and $P_\lambda(\mathbf 1)=1$.
We claim it is irreducible over $\R$. In a factorization into two nonconstant
polynomials, the degrees in each variable add. Hence the factors would
use disjoint nonempty sets of edges. The monomial support would be the
Cartesian product of the two supports, since each monomial in the product
arises in just one way. No elementary square can use both sets. Otherwise
choose two edges of the square, one in each set, and assign spins so that
exactly those two products on the square are negative. This is possible
since their product around the square is positive. Extend the spins to the
cube. Its edge pattern and the all-positive pattern both have positive mass.
Taking the first set of edges from the former and the second set from the
latter would give a square with one negative edge, violating parity.
At each vertex any two perpendicular incident edges lie in an elementary
square of the cube. Parallel incident edges can be joined through a
perpendicular one since $d\ge2$. Connectivity now forces all edges into
one set, proving the claim.

Put $u_f=\exp(2\beta s_f)$. The tilt weight is
$\exp(-\beta\sum_{f\in B}s_f)\prod_{f\in B:\ X_f=1}u_f$.
Thus the tilted probability of $X_e=1$ is
$u_e\partial_{u_e}P_\lambda(u)/P_\lambda(u)$ and the tilted mean is
$2u_e\partial_{u_e}\log P_\lambda(u)-1$. If the two means agreed for every
shift on $B$, the two polynomials $P,Q$ would satisfy
\[
 Q\,\partial_{u_e}P=P\,\partial_{u_e}Q
\]
on the positive orthant and hence identically. The irreducible $P$ cannot
divide its nonzero derivative of lower degree in $u_e$. Unique factorization
then gives $P\mid Q$. The degrees in every variable and the normalization
at $\mathbf 1$ give $P=Q$, contrary to the different edge laws. Thus a finite
tilt separates the means. By continuity one can take the shift rational.

\smallskip
\noindent\emph{Eliminating coincidences at the original couplings.}
Draw two independent parents given $J$. On a fixed cube as above remove
$x=J_B$ from both, and condition on the transformed pair and $J_{B^c}$.
The vector $x$ still has its product Gaussian law. If the transformed
marginals on the cube differ, the difference of their means at $e$
after tilting back is a nonzero real analytic function of $x$, by the
polynomial argument. Its zero set has Lebesgue measure zero. To see this,
in one variable use isolated zeros. In higher dimensions choose a rational
value of the last coordinate giving a nonzero function of the others.
The sections vanishing identically in the last coordinate have base points
in the null set of this function by induction, and Fubini handles the
remaining sections.

Removing $x$ is an invertible tilt of the cube marginals themselves. Thus
the probability that the original marginals differ on this cube but the
two means agree is zero. Apply this to a countable exhaustion by cubes
containing $e$. If $\kappa_J$ is almost surely atomless, the two parents
are almost surely distinct, hence differ on some such cube. The probability
of equality of their means is therefore zero. Given $J$ this coincidence
probability is the sum of squared atom masses of $K_e(J)$, so $K_e(J)$
is atomless almost surely. The bijection $F_{-J_e}$ preserves atomlessness.
\end{proof}

\section{Dispersed observations of binary variables}\label{sec:dispersed}

Fix $0<\beta<\infty$. For a positive integer $n$ let $\nu^0$ be a random
probability measure on $\{-1,1\}^n$ and $K_1^0,\ldots,K_n^0$ random probability
measures on $[-1,1]$. Call their collection the cavity data. Let $x$ be a
vector of $n$ independent standard normals, independent of the joint cavity
data. Write $X_i$ for the sign coordinates and put
\[
 \nu_x=\frac{\exp(\beta x\cdot X)}{\nu^0(\exp(\beta x\cdot X))}\,\nu^0,
 \qquad B_i(u)=\int F_u(a)\,K_i^0(da),\qquad
 \Delta_i(x)=\nu_x X_i-B_i(x_i).
\]
The sign law can depend on all the target measures $K_i^0$.

\begin{proposition}\label{prop:dispersed}
Let $H$ be nonnegative with a fixed law. Suppose that for every finite $n$
one can realize $H$ with the experiment above so that
\begin{enumerate}
\item the $K_i^0$ are independent and identically distributed with a law
$\mathcal K$ common to all $n$, concentrated on measures of infinite support,
\item $(K_1^0,\ldots,K_n^0,x)$ is independent of $H$,
\item $\E[\Delta_i(x)^2\mid H]\le H$ for every $i$.
\end{enumerate}
Then for every $P>0$,
\[
 \Pr(H\le z)\le C_{P,\beta,\mathcal K}\,z^P\qquad(z>0).
\]
The experiments need no joint realization as $n$ varies.
\end{proposition}

The proof uses a finite estimate that allows the target laws to vary.
If all discrepancies are small, a bound on Jacobian minors restricts
the number of large eigenvalues of the sign second moment matrix.
The corresponding linear forms then predict products of a few randomly
chosen signs when tested against functions of those forms. Varying the
chosen Gaussian coordinates forces a family of rational functions to
satisfy a finite-dimensional constraint. The positive definiteness of
a moment matrix bounds how often this can happen.

\subsection*{Parameters and the finite estimate}

Fix $p>0$. For $0<\varepsilon<1$ take
\[
 n=\lceil\varepsilon^{-1/16}\rceil,\qquad
 r\in\N,\quad r>4(p+2),\qquad b=\frac1{32r}.
\]
Fix $0<d_0<\cdots<d_{r+1}<b/2$ with $d_{j+1}=100(r+2)d_j$.
Set
\[
 R_0=r+1,\qquad N=2R_0,\qquad
 M=4\big(1+R_0(R_0-1)+N(N-1)/2\big).
\]
Choose a fixed integer $k$ so large that
\[
 d_0\big(k/M-(r+1)/2\big)>p+1 .
\]
We take $\varepsilon$ sufficiently small that $n\ge k$. Draw an ordered
tuple $I$ of $k$ distinct indices uniformly and independently of the
experiment, including $H$ when present. We also write $I$ for its set
of indices. In this section $d$ will denote one of the exponents $d_j$.

Write $\nu=\nu_x$, $X=(X_i)_{i=1}^n$ and $\Delta=(\Delta_i)_{i=1}^n$.
Define the events
\[
 \mathcal A=\{\max_i |\Delta_i(x)|\le\varepsilon\},\qquad
 \mathcal R=\{s_r(\Delta'(x)/n)<\varepsilon^b\},
\]
where $s_r$ is the $r$th largest singular value of the indicated matrix.
On $\mathcal R$ the matrix $R=\nu[XX^{\mathsf T}]/n$ has at most $r$
eigenvalues above $c_\beta\varepsilon^b$, as proved below. In particular
one of the $r+1$ intervals
$[\varepsilon^{d_{j+1}},\varepsilon^{d_j})$, $0\le j\le r$,
contains no eigenvalue for all sufficiently small $\varepsilon$.
Use the first such $j$ and put $d=d_j$, $D=d_{j+1}$.
Let $v_1,\ldots,v_m$ be orthonormal eigenvectors for all the
eigenvalues at least $\varepsilon^d$, counted with multiplicity.
Then $m\le r$ and the remaining eigenvalues are at most $\varepsilon^D$.
Choose bases measurably, for instance by orthogonalizing projections of
the coordinate vectors in order on each eigenspace.

Put $W_l=v_l\cdot X/\sqrt n$ and $W=(W_l)_{l=1}^m$, so $|W|\le1$.
Let $h_i(W)$ be the $L^2(\nu)$ projection of $X_i$ onto the linear
span of the $W_l$, with no constant added. Write
$\operatorname{clip}(u)=\max(-1,\min(1,u))$ and
$\bar h_i=\operatorname{clip}\circ h_i$.
Empty spans and products have their usual conventions.
On $\mathcal R$ let $\mathcal T$ denote the simultaneous tests
\begin{align}
 \nu|h_i(W)-\bar h_i(W)|&\le3\varepsilon^{7d}
                  &&(i\in I), \label{eq:disp-clip}\\
 \left|\nu\left[\varphi(W)
 \left(\prod_{i\in A}X_i-\prod_{i\in A}\bar h_i(W)\right)\right]\right|
 &\le 5k\varepsilon^{6d} &&(A\subseteq I)
 \label{eq:disp-test}
\end{align}
for every $\varphi$ on the Euclidean unit ball in $\R^m$ with
$|\varphi|\le1$ and Lipschitz constant at most $\varepsilon^{-10d}$.
One may use a countable uniformly dense family for these tests, by
separability in the uniform norm.

For fixed $0<K<\infty$ and $\eta>0$, define $\mathcal B$ by requiring
\begin{equation}\label{eq:disp-compact}
 |x_i|\le K,\qquad
 \left(\int a^{l+u}\,K_i^0(da)\right)_{0\le l,u\le R_0}
 \ \ge\ \eta\,\mathrm{Id}
 \qquad (i\in I).
\end{equation}
The matrix inequality is in the sense of quadratic forms. The event used
in the Gaussian estimate is
\[
 G=\mathcal A\cap\mathcal R\cap\mathcal T\cap\mathcal B .
\]

\begin{lemma}\label{lem:fibre}
In the finite experiment, assume only the independence of the standard
Gaussian vector $x$ from the joint cavity data and the independent uniform
choice of $I$ above. As $\varepsilon\downarrow0$,
\[
 \Pr(\mathcal A\setminus\mathcal R)=o(\varepsilon^p),\qquad
 \Pr(G)=o(\varepsilon^p).
\]
For every realization on $\mathcal R$, the probability over $I$ alone
that $\mathcal T$ fails is $o(1)$ uniformly in that realization.
All bounds are uniform in the law of the cavity data, with the displayed
parameters fixed.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:dispersed} from Lemma~\ref{lem:fibre}]
Take $p=4P$ and fix the parameters above in terms of $p$. Each target
moment matrix in \eqref{eq:disp-compact} is almost surely positive
definite, since a nonzero polynomial of degree at most $R_0$ cannot
vanish on an infinite support. Choose $K$ large and $\eta$ small so that
$\Pr(\mathcal B^c)\le1/8$ by a union bound over $k$ indices.
The same bound holds given $E=\{H\le\varepsilon^4\}$ whenever this event
has positive probability, by the independence assumption.

If $\Pr(E)\ge\varepsilon^p$, then
$\Pr(\mathcal A^c\mid E)\le n\varepsilon^2$ by the conditional second
moment bound. The first estimate of the lemma gives
$\Pr(\mathcal A\setminus\mathcal R\mid E)=o(1)$.
The independent choice of $I$ gives the same $o(1)$ bound for
$\Pr(\mathcal R\cap\mathcal T^c\mid E)$. Thus $\Pr(G)\ge\varepsilon^p/2$
for sufficiently small $\varepsilon$, contradicting the other estimate
of the lemma. This gives the conclusion at $z=\varepsilon^4$ for all
sufficiently small $z$, and increasing the constant covers all $z>0$.
Only the lower bound on $\Pr(G)$ used $E$. In particular we made no
assumption on the conditional law of the Gaussian vector given both
$H$ and the cavity data.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fibre}]
Throughout the proof constants may depend on the fixed parameters, including
$\beta,K,\eta$, and are independent of $n$ and the cavity data.

\smallskip
\noindent\emph{Jacobian minors and the spectrum.}
For any fixed function $Y$ of the signs,
\[
 \partial_{x_j}\nu_x Y
 =\beta\big(\nu_x[YX_j]-(\nu_x Y)(\nu_x X_j)\big).
\]
For $|Y|\le1$ this derivative and each of its first partial derivatives
are bounded in terms of $\beta$ alone, by applying the formula to each
expectation. Also $\partial_u F_u(a)=\beta(1-F_u(a)^2)$, with uniformly
bounded derivative in $u$. Thus each entry of the discrepancy Jacobian and
each of its partial derivatives is uniformly bounded. More precisely,
\[
 \Delta'(x)=\beta\operatorname{Cov}_{\nu}(X)
         -\operatorname{diag}(B_i'(x_i)),\qquad |B_i'(x_i)|\le\beta .
\]

Suppose $s_r(\Delta'(x)/n)\ge\varepsilon^b$. The sum of the squared $r$ by $r$
minors of $\Delta'(x)$ is the $r$th elementary symmetric function of its
squared singular values. This follows by expanding the coefficient
of $u^r$ in $\det(\mathrm{Id}+u \Delta'(x)^{\mathsf T}\Delta'(x))$ first in
principal minors and then by Cauchy--Binet. The sum is at least
$n^{2r}\varepsilon^{2br}$ and there are at most $n^{2r}$ terms. Some
minor therefore has absolute determinant at least $\varepsilon^{br}$.

Choose $T=C_p\sqrt{\log(1/\varepsilon)}$ with $C_p$ large enough that
$\Pr(\max_i |x_i|>T)=o(\varepsilon^p)$ by the Gaussian tail bound.
Fix the row and column sets of a minor and condition on the cavity data
and the coordinates outside the column set. The active variables have
the standard $r$-dimensional Gaussian law. Consider the map from these
variables to the $r$ indicated discrepancies. At a point with absolute
Jacobian determinant at least $\varepsilon^{br}$, its least singular
value is at least $c\varepsilon^{br}$ by the uniform norm bound.
Cover $[-T,T]^r$ by at most $C(1+T)^r\varepsilon^{-br^2}$ cubes of side
$c'\varepsilon^{br}$. In any cube meeting the determinant condition, fix
one such point and denote the derivative there by $A_0$. The second
derivative bound allows $c'$ so small that the derivative differs from
$A_0$ by at most $c\varepsilon^{br}/2$ in operator norm throughout the
cube. Integrating along each segment gives a lower bound of
$c\varepsilon^{br}/2$ times the segment length on the distance between
the images of its endpoints. The map is injective there. The part of
the cube satisfying the determinant condition and mapping into
$[-\varepsilon,\varepsilon]^r$ has volume at most
$(2\varepsilon)^r\varepsilon^{-br}$ by change of variables.
The Gaussian density is bounded. Summing over cubes and minors gives
\[
 \Pr(\mathcal A\setminus\mathcal R)
 \le o(\varepsilon^p)
    + C n^{2r}(1+T)^r\varepsilon^{r-(r+1)br}
 =o(\varepsilon^p),
\]
since the exponent after allowing for $n^{2r}$ is $(27r-1)/32>p$.

On $\mathcal R$, adding back the diagonal shows that
$\operatorname{Cov}_\nu(X)/n$ has at most $r-1$ eigenvalues at least
$\beta^{-1}\varepsilon^b+1/n$ by the singular value bound. Adding
$(\nu X)(\nu X)^{\mathsf T}/n$ increases that count by at most one,
by restriction to the orthogonal complement of $\nu X$.
Since $1/n\le\varepsilon^{1/16}$, we may use
$c_\beta=1+\beta^{-1}$ in the spectral assertion defining $W$.

\smallskip
\noindent\emph{Random indices and clipping.}
Fix any realization on $\mathcal R$. The Gram matrix
$\nu[WW^{\mathsf T}]$ is diagonal with entries the selected eigenvalues
$\lambda_l\ge\varepsilon^d$. Since $\nu[h_i(W)^2]\le1$, the coefficient
vector of $h_i$ has length at most $\varepsilon^{-d/2}$.
Put $U_i=X_i-h_i(W)$. We have
$\nu[X_i W_l]=\sqrt n\,\lambda_l(v_l)_i$, so
\[
 h_i(W)=\sqrt n\sum_l(v_l)_i W_l,\qquad
 \nu[UU^{\mathsf T}]/n=R-\sum_l\lambda_l v_lv_l^{\mathsf T}.
\]
The last matrix has norm at most $\varepsilon^D$. For $|Y|\le1$,
Cauchy--Schwarz applied to $\nu[(v\cdot U)Y]$ for every unit $v$ gives
\begin{equation}\label{eq:disp-res}
 \frac1n\sum_i|\nu[U_iY]|^2\le\varepsilon^D .
\end{equation}

Partition the unit ball into at most $C_r\varepsilon^{-20rd}$ cells
of diameter at most $\varepsilon^{20d}$, using a cubical mesh.
Fix all but one position of $I$, and let $i$ be the remaining uniform
index. For any product $Y_0$ of a subset of the other selected signs,
apply \eqref{eq:disp-res} to $Y=Y_0\mathbf 1_{\{W\in Q\}}$ for each cell
$Q$. Averaging absolute values by Cauchy--Schwarz gives
\[
 \E_i\sum_Q|\nu[U_iY_0\mathbf 1_{\{W\in Q\}}]|
 \le C_r\left(\frac n{n-k+1}\right)^{1/2}
                 \varepsilon^{D/2-20rd}.
\]
By Markov's inequality, except for $o(1)$ of the tuples the sum is
at most $\varepsilon^{9d}$ simultaneously for all $k$ positions and
all $2^{k-1}$ products at each position. Indeed
$D/2-(20r+9)d>0$, uniformly over the finite list of exponents.
For such a tuple, approximate a test $\psi(W)$ by one value per cell.
As $\nu|U_i|\le\|U_i\|_2\le1$ by orthogonal projection, this gives
\begin{equation}\label{eq:disp-mesh}
 |\nu[U_iY_0\psi(W)]|\le2\varepsilon^{9d}
 \quad\text{if }|\psi|\le1,\quad
 \operatorname{Lip}(\psi)\le\varepsilon^{-11d}.
\end{equation}
The bound holds for all these functions at once.

Take $Y_0=1$ and
$\psi=\operatorname{clip}((h_i-\bar h_i)/\varepsilon^{7d})$.
The function $u\mapsto u-\operatorname{clip}(u)$ is $1$-Lipschitz,
so this test is admissible. Since $|X_i|\le1$, pointwise
\[
 (h_i(W)-X_i)\psi(W)\ge
 |h_i(W)-\bar h_i(W)|-\varepsilon^{7d}.
\]
Indeed where $|h_i-\bar h_i|\ge\varepsilon^{7d}$ the test has the
sign of the excess and absolute value one, and elsewhere the left side
is nonnegative. This proves \eqref{eq:disp-clip}. Now replace the factors
$X_i$ in \eqref{eq:disp-test} one at a time. At each step the product
of the unreplaced signs other than $X_i$ gives $Y_0$. Multiply $\varphi$
by the already clipped factors to get $\psi$, whose Lipschitz constant
is at most $\varepsilon^{-10d}+k\varepsilon^{-d/2}\le\varepsilon^{-11d}$.
Equation~\eqref{eq:disp-mesh} and the clipping bound give an error at most
$2\varepsilon^{9d}+3\varepsilon^{7d}$ per step. This proves
\eqref{eq:disp-test} and the uniform assertion about $\mathcal T$.

\smallskip
\noindent\emph{Comparison in one Gaussian fibre.}
Fix $I$, the cavity data and the unselected coordinates. The remaining
$k$ variables still have their product Gaussian law. Partition the
section of $G$ according to $(j,m)$. In each nonempty class fix one
point $x$ as an anchor. For any other point $y$ of that class use
$\nu,W,h_i$ at $x$ and $\nu',W',h'_i$ at $y$. The vectors $x,y$
agree off $I$. The two laws have density ratio
\[
 \frac{d\nu'}{d\nu}=\frac{P_t(X)}{\nu P_t(X)},\qquad
 P_t(X)=\prod_{i\in I}(1+t_i X_i),\qquad
 t_i=\tanh(\beta(y_i-x_i)).
\]
Every $|t_i|\le\tau=\tanh(2\beta K)<1$, so $P_t$, its reciprocal and
both density ratios are bounded in terms of $\beta,K,k$.

Each component of $W'$ is a unit-vector combination of $X/\sqrt n$.
Projecting it onto the span of $W$ leaves a residual of $L^2(\nu)$
norm at most $\varepsilon^{D/2}$ by the matrix bound on $U$.
The projection has coefficient norm at most $\varepsilon^{-d/2}$,
since the component has norm at most one. Applying this in both directions
gives matrices $A,B$ such that
\[
 \|W'-AW\|_{L^2(\nu)},\ \|W-BW'\|_{L^2(\nu')}
       \le\sqrt r\,\varepsilon^{D/2},
 \qquad \|A\|,\ \|B\|\le\sqrt r\,\varepsilon^{-d/2}.
\]
Here vector norms in $L^2$ use Euclidean length. Either error bound holds
under the other law up to a constant.

For $|t|\le\tau$ put $f_t(a)=(a+t)/(1+ta)$ and
$g_i(t)=f_t(\bar h_i(W))$. For any $\varphi$ bounded by one on the unit
ball with Lipschitz constant at most $\varepsilon^{-4d}$, we have
\begin{equation}\label{eq:disp-tilted}
 \big|\nu'[\varphi(W)(X_i-g_i(t_i))]\big|\le C\varepsilon^{6d}
 \qquad (i\in I).
\end{equation}
Indeed first reduce $X_i(1+t_iX_i)$ to $X_i+t_i$ in the numerator
of the tilted expectation. Expand the other factors. Apply
\eqref{eq:disp-test} at $x$ to the distinct signs in each term, with
test $\varphi$ or $\varphi f_{t_i}(\bar h_i)$ as required. These tests
are admissible since $|f_t|\le1$ and $|f_t'|$ is uniformly bounded on
$[-1,1]$ for $|t|\le\tau$, while $\bar h_i$ has Lipschitz constant at
most $\varepsilon^{-d/2}$. After replacement the factor at $i$ is
\[
 \bar h_i+t_i-f_{t_i}(\bar h_i)(1+t_i\bar h_i)=0 .
\]
The finitely many error terms and the reciprocal normalizer are bounded
as in \eqref{eq:disp-tilted}.

We next use the test at $y$. Let $\Pi$ denote nearest-point projection
onto the unit ball. Replacing $\varphi(W)$ by $\varphi(\Pi BW')$ costs
$O(\varepsilon^{D/2-4d})$ in $L^1(\nu')$ since $\Pi$ is nonexpansive.
As a function of $W'$ the new test has Lipschitz constant at most
$\sqrt r\,\varepsilon^{-4d-d/2}\le\varepsilon^{-10d}$. Hence
\eqref{eq:disp-test} at $y$ with a singleton subset gives
\[
 \big|\nu'[\varphi(W)(X_i-\bar h'_i(W'))]\big|\le C\varepsilon^{6d}.
\]
By \eqref{eq:disp-clip} at $y$ and the approximation of $W'$ by $AW$,
we may replace $\bar h'_i(W')$ by $\ell_i(W)=h'_i(AW)$ at cost at most
$3\varepsilon^{7d}+C\varepsilon^{(D-d)/2}$ in $L^1(\nu')$.
The linear form $\ell_i$ has coefficient norm at most
$\sqrt r\,\varepsilon^{-d}$. Subtracting from \eqref{eq:disp-tilted}
therefore gives
\[
 |\nu'[\varphi(W)Z_i]|\le C\varepsilon^{6d},
 \qquad Z_i=g_i(t_i)-\ell_i(W).
\]
Use $\varphi(W)=\operatorname{clip}(Z_i/\varepsilon^{2d})$.
Its Lipschitz constant is at most $C\varepsilon^{-3d}\le\varepsilon^{-4d}$
for small $\varepsilon$. Since $Z_i\varphi(W)\ge |Z_i|-\varepsilon^{2d}$,
we obtain $\nu'|Z_i|\le C\varepsilon^{2d}$. The bound
$|Z_i|\le C\varepsilon^{-d}$ and the bounded density ratio now give
$\|Z_i\|_{L^2(\nu)}\le C\varepsilon^{d/2}$.

In the anchor space $L^2(\nu)$ let $V$ be the span of $1,W_1,\ldots,W_m$
and let $\Pi_V$ be orthogonal projection onto it. The functional
$L_y(v)=\nu' v$ on $V$ has norm at most $C$ by the density bound and
$L_y(1)=1$. For every $i\in I$ we have proved
\begin{equation}\label{eq:disp-net}
 \begin{aligned}
 \|g_i(t_i)-\Pi_V g_i(t_i)\|_{L^2(\nu)}&\le C\varepsilon^{d/2},\\
 |L_y(\Pi_V g_i(t_i))-B_i(y_i)|&\le C\varepsilon^{d/2}.
 \end{aligned}
\end{equation}
The first line uses $\ell_i(W)\in V$. For the second, use the first
line and the density bound, \eqref{eq:disp-tilted} with $\varphi=1$,
and $|\Delta_i(y)|\le\varepsilon$.

The same functional works for all $k$ indices. Cover the set of
functionals on $V$ with the indicated norm bound and value one on $1$
by an $\varepsilon^{d/2}$-net with centers in this set. A maximal
separated subset has at most $C\varepsilon^{-(r+1)d/2}$ points by
packing balls of half this radius in dimension at most $r+1$.
As $\|\Pi_V g_i(t_i)\|_2\le1$, replacing $L_y$ by a net member $L$
preserves \eqref{eq:disp-net} with a larger constant. For each fixed
$L$ the two conditions at $i$ now restrict only $y_i$.

\smallskip
\noindent\emph{One-coordinate interpolation.}
Fix a net member $L$ and one $i\in I$. Write
$a_0=\bar h_i(W)$, $K_i=(F_{x_i})_\#K_i^0$ and
$t=\tanh(\beta(y_i-x_i))$. By composition of the single-coordinate tilts,
\[
 g_i(t)=f_t(a_0),\qquad B_i(y_i)=\int f_t(a)\,K_i(da).
\]
The moment matrix of $K_i$ through degree $R_0$ is bounded below by
$c\,\mathrm{Id}$ for some uniform $c>0$. Indeed the pairs $(x_i,K_i^0)$
satisfying \eqref{eq:disp-compact} form a compact set for weak convergence
of the measures. Every such measure has at least $R_0+1$ support points,
since otherwise a nonzero polynomial of degree at most $R_0$ would vanish
on its support. The continuous injection $F_{x_i}$ preserves this property.
Thus the least eigenvalue after the tilt is positive everywhere and depends
continuously on the pair, as required.

Call a parameter $t$ eligible if $|y_i|\le K$ and
\eqref{eq:disp-net} holds for this $i$ with $L$ in place of $L_y$ and
the enlarged constant. Suppose there are $N$ eligible parameters
with pairwise distances at least $\delta=\varepsilon^{d/M}$. In the
interpolation argument write $t_1,\ldots,t_N$ for these parameter values
at the same index $i$.

For $s=R_0$ or $s=N$ put $Q_s(a)=\prod_{j=1}^s(1+t_j a)$.
The polynomials
\begin{equation}\label{eq:disp-basis}
 Q_s,\quad Q_s f_{t_1},\ldots,Q_s f_{t_s}
\end{equation}
form a basis through degree $s$. In the monomial basis their coefficient
matrix has norm at most $C$ and inverse norm at most
$C\delta^{-s(s-1)/2}$. For the latter assertion evaluate the columns
at $0$ and at $s$ fixed distinct points $a_1,\ldots,a_s\in(0,1)$.
Evaluation is an invertible fixed change of coordinates. Remove $Q_s$
from each row, which costs bounded factors above and below since
$|t_j|\le\tau<1$. Subtract $t_j$ times the first column from column
$j+1$. The first row is now $(1,0,\ldots,0)$, and the remaining block
has entries
\[
 f_{t_j}(a_l)-t_j=\frac{a_l(1-t_j^2)}{1+a_l t_j}.
\]
The determinant after taking out the row and column factors is
$\det[(1+a_l t_j)^{-1}]_{l,j=1}^s$. Multiplying by
$\prod_{l,j}(1+a_l t_j)$ gives a polynomial alternating in each list
separately, of degree at most $s-1$ in each variable. It must therefore
be a constant times the product of the two Vandermonde determinants.
The constant has modulus one. Indeed in the reciprocal determinant
the series in $t_j$ has zero coefficients whenever two column exponents
coincide. Its lowest possible total degree is $s(s-1)/2$, so multiplying
by the denominators does not affect the coefficient of
$\prod_j t_j^{j-1}$. By expanding the columns this coefficient is
$\det[(-a_l)^{j-1}]_{l,j=1}^s$. This proves the determinant lower bound
$c\delta^{s(s-1)/2}$, including when a parameter is zero.
The coefficient entries are bounded by expansion of the polynomials,
so the inverse estimate follows by cofactors.

There are $R_0+1$ vectors $1,\Pi_V f_{t_1}(a_0),\ldots,
\Pi_V f_{t_{R_0}}(a_0)$ in $V$, whose dimension is at most $R_0$.
Choose coefficients $\alpha_0,\ldots,\alpha_{R_0}$ of Euclidean
norm one giving a zero linear combination. Write
\[
 \alpha_0+\sum_{j=1}^{R_0}\alpha_j f_{t_j}(a)
      =\frac{P(a)}{Q_{R_0}(a)}.
\]
By the first line of \eqref{eq:disp-net} the right side at $a_0$
has $L^2(\nu)$ norm at most $C\varepsilon^{d/2}$. From
\eqref{eq:disp-basis} with $s=R_0$ the Euclidean norm of the monomial
coefficients of $P$ is between $c\delta^{R_0(R_0-1)/2}$ and $C$.
The moment bound, and the bounds above and below on the denominators
over $[-1,1]$, give
\begin{equation}\label{eq:disp-square}
 \int\frac{P(a)^2}{Q_N(a)}\,K_i(da)\ge c\delta^{R_0(R_0-1)},\qquad
 \left\|\frac{P(a_0)^2}{Q_N(a_0)}\right\|_{L^2(\nu)}
       \le C\varepsilon^{d/2}.
\end{equation}
The second inequality follows by multiplying $P(a_0)/Q_{R_0}(a_0)$
by $P(a_0)Q_{R_0}(a_0)/Q_N(a_0)$, which is uniformly bounded.

Now $P^2$ has degree at most $N=2R_0$. Applying \eqref{eq:disp-basis}
with $s=N$ expresses $P^2/Q_N$ as a linear combination of
$1,f_{t_1},\ldots,f_{t_N}$ with coefficient norm at most
$C\delta^{-N(N-1)/2}$. By the second line of \eqref{eq:disp-net}
for these $N$ parameters and $L(1)=1$,
\[
 \left|\int\frac{P(a)^2}{Q_N(a)}\,K_i(da)
     - L\left(\Pi_V\frac{P(a_0)^2}{Q_N(a_0)}\right)\right|
 \le C\varepsilon^{d/2}\delta^{-N(N-1)/2}.
\]
The functional term is at most $C\varepsilon^{d/2}$ in absolute value
by \eqref{eq:disp-square}. Comparing with the lower bound there gives
\[
 c\le C\varepsilon^{d/2}\delta^{-R_0(R_0-1)-N(N-1)/2}=o(1),
\]
by the choice of $M$. This proves the assertion about eligible parameters.

\smallskip
\noindent\emph{Gaussian mass.}
A maximal $\delta$-separated subset of the eligible parameters gives a
cover by at most $N-1$ intervals of radius $\delta$. On $[-K,K]$ the
derivative of $y_i\mapsto t$ is at least $\beta(1-\tau^2)>0$.
The allowed values of $y_i$ thus have standard Gaussian mass at most
$C\delta$. For a fixed net member the coordinate restrictions are separate,
so their joint mass is at most $(C\delta)^k$. Summing over the net gives
the bound
\[
 C\varepsilon^{d(k/M-(r+1)/2)}
\]
for the mass of the class. This estimate holds for every nonempty section
with any choice of anchor, so it requires no measurable selection of
anchors across fibres. Summing over the finitely many classes and using
$d\ge d_0$ gives $o(\varepsilon^p)$ uniformly. Integration over the
fixed data completes the bound for $G$.
\end{proof}

\end{document}